\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.95in,bottom=.81in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\makeatletter
\def\ps@lemma{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\normalfont\small
    \textit{Project Lemma}\enspace\PLnumber\hfil
    \@date\enspace$\cdot$\enspace Version~\PLversion}%
    \vskip4pt\hrule height .35pt}}%
  \def\@oddfoot{\normalfont\small\hfil\thepage\hfil}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \par\begingroup\centering
  {\LARGE\bfseries\@title\par}\vskip10pt
  {\large\@author\par}\endgroup\vskip5pt}
\makeatother
\newcommand{\PLsubjects}[2]{\par\begingroup\small
  \noindent\textbf{Keywords}\quad #1\par
  \noindent\textbf{Mathematics Subject Classification (2020)}\quad #2\par\endgroup}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{plain}
\newcommand{\PLreferences}{%
  \small\let\PLorigbib\thebibliography
  \renewcommand{\thebibliography}[1]{\PLorigbib{##1}%
    \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}}
\newcommand{\PLnumber}{003}
\newcommand{\PLversion}{1.0.5}
\DeclareMathSizes{10}{10}{8}{7}
\ifdefined\XeTeXversion\else
  \IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\fi
\ifdefined\XeTeXversion
\newcommand{\PLpaint}[2]{#2}
\newcommand{\PLbox}[2]{\begingroup\setbox0=\hbox{\kern\fboxsep #2\kern\fboxsep}%
\rlap{\PLpaint{#1}{\vrule width\wd0 height\ht0 depth\dp0}}\box0\endgroup}

\else
\usepackage{xcolor}
\let\PLbox\colorbox
\let\PLpaint\textcolor
\definecolor{sea}{HTML}{185B61}
\definecolor{hot}{HTML}{AA3926}
\definecolor{ice}{HTML}{F1F4F5}
\fi
\hypersetup{pdftitle={Four-Point Reflection Expansion and Critical Restricted Sumsets in Prime Cyclic Groups},pdfauthor={Troy Valiyaparampil},
  pdfsubject={The sharp lower bound for off-diagonal reflections of a progression-free quartet and its application to restricted sums.},
  pdfkeywords={restricted sumsets, critical pairs, prime cyclic groups, sums of dilates, MSC 11B13, 11B30}}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\rsum}{\mathbin{\widehat{+}}}
\title{Four-Point Reflection Expansion and\\Critical Restricted Sumsets in Prime Cyclic Groups}
\author{Troy Valiyaparampil\\{\small Independent researcher}}
\date{19 December 2026}
\newcommand{\datatitle}[2]{\par\smallskip\refstepcounter{table}\label{#1}%
  \noindent{\normalfont\small\textbf{Table~\thetable.} #2\par}\smallskip}
\newcommand{\figtitle}[2]{\par\smallskip\refstepcounter{figure}\label{#1}%
  \noindent{\normalfont\small\textbf{Figure~\thefigure.} #2\par}\medskip}
\newcommand{\PLat}[3]{\put(#1,#2){\makebox(0,0){#3}}}

\begin{document}
\maketitle
\begin{abstract}
Let \(A,B\subseteq\Fp\), where \(p\) is prime, \(|B|=4\), \(k=|A|\ge7\),
and \(k+8\le p+1\). If the restricted sumset has size \(k+2\), then
the ordinary sumset cannot have size \(p-1\). This follows from
Zhang and Li's earlier classification. We give an independent
Lean-verified proof via the defect reduction of Li, Long and Liang.
We show that a four-point set with no nontrivial
three-term arithmetic progression has at least eight distinct
off-diagonal reflections in every prime field of order at least seventeen.
A collision reduces the problem to two affine templates. Exact arithmetic
checks the resulting rational parameters and the finitely many primes
where distinct rational values can coalesce.
\end{abstract}
\PLsubjects{restricted sumsets, critical pairs, prime cyclic groups, sums of dilates}{11B13, 11B30}

\section{Related work and the endpoint}

The restricted sumset \(A\rsum B\) consists of the sums \(a+b\), with
\(a\in A\), \(b\in B\), and \(a\ne b\). For unequal set sizes, the
Alon--Nathanson--Ruzsa lower bound is
\(\min\{p,|A|+|B|-2\}\) \cite{anr}. Li, Long and Liang call a pair
critical when equality holds in the range of interest \cite{lll}.
They refute a wider inverse conjecture of Liu and Qian and isolate
the band
\[
    |A|+|B|\le |A+B|\le p-1.
\]
Their Theorem~4.9 excludes the upper endpoint for \(|B|=3\) in that range.
Zhang and Li's earlier classification settles the full size-gap range
\cite[Theorem~1.1 and Table~1]{zhangli}. Here \(k+4\le p-3\), and
their exceptional orbit \((p,k,|B|)=(13,7,4)\) fails \(k+8\le p+1\).
The remaining common-endpoint progressions give \(|A+B|=k+3\).
Thus the whole band is excluded under
the size conditions of \cite[Conjecture~4.1]{lll}. The independent
argument below uses a bound for every progression-free quartet.
At the endpoint seven residues would have to hold at least eight
distinct reflections.

\begin{theorem}\label{thm:sum}
Let \(p\) be prime and \(A,B\subseteq\Fp\), with \(|B|=4\) and
\(k=|A|\ge7\). If \(k+8\le p+1\) and \(|A\rsum B|=k+2\), then
\(|A+B|\ne p-1\).
\end{theorem}

For a finite set \(B\subseteq\Fp\), define its off-diagonal reflection set by
\[
    R(B)=\{2b-c:b,c\in B,\ b\ne c\}.
\]
In odd characteristic, \(B\cap R(B)=\varnothing\) precisely when
\(B\) contains no nontrivial three-term arithmetic progression.

\begin{theorem}\label{thm:ref}
For every prime \(p\ge17\), if \(B\subseteq\Fp\) has four elements
and \(B\cap R(B)=\varnothing\), then \(|R(B)|\ge8\).
\end{theorem}

The case \(B=\{0,1,3,11\}\) in \(\mathbb F_{17}\) gives
\(R(B)=\{2,4,5,6,8,12,14,16\}\), proving sharpness.

\section{Reduction to reflections}

\begin{proof}[Proof of Theorem~\ref{thm:sum} from Theorem~\ref{thm:ref}]
This is the specialization of the defect argument in
\cite[Theorem~4.8]{lll}. Suppose \(|A+B|=p-1\) and put
\(D=(A+B)\setminus(A\rsum B)\). Each element of \(D\) has only
diagonal representations, so
\[
    p-1-(k+2)=|D|\le |A\cap B|\le4.
\]
The condition \(k+8\le p+1\) gives \(|D|\ge4\). Thus \(B\subseteq A\),
\(D=\{2b:b\in B\}\), and \(p-k=7\). Since \(k\ge7\) and \(p\) is
prime, \(p\ge17\). If \(b,c\in B\), \(b\ne c\), and \(2b-c\in A\),
then \((2b-c)+c=2b\) would give an unequal-summand representation of
an element of \(D\). The summands differ because \(2\) is invertible.
Consequently \(R(B)\subseteq\Fp\setminus A\). This gives
\(B\cap R(B)=\varnothing\) and \(|R(B)|\le7\), contrary to
Theorem~\ref{thm:ref}.
\end{proof}

\section{The reflection bound}

\begin{proof}
Suppose \(|R(B)|\le7\). Among the twelve off-diagonal expressions,
there is an equality \(2a-b=2c-d\) between distinct ordered pairs.
It forces \(a\ne c\) and \(b\ne d\). The possible identifications
left are \(b=c\) and \(d=a\), and they cannot both hold since that
would give \(3(a-c)=0\). Every affine bijection
\(f(z)=uz+v\) commutes with reflection in the sense that
\(f(2a-b)=2f(a)-f(b)\).

If \(b=c\), then \(d=3c-2a\). Sending \(a,c\) to \(0,1\) gives
\(d\) the image \(3\). If \(d=a\), interchanging the ordered pairs
gives the same case. If all four points differ, send \(c,a\) to
\(0,1\) and let \(x\) be the image of \(d\). The equality
\(b-d=2(a-c)\) gives \(b\) the image \(x+2\).
For a contradiction it suffices to force eight distinct values.
Table~\ref{tab:forms} selects eight candidates from each template.
\[
\begin{array}{c@{\quad}l}
\mathrm{I}:\ \{0,1,3,x\} &
 -x,\ 2-x,\ 6-x,\ -3,\ -1,\ 2,\ 5,\ 6,\\
\mathrm{II}:\ \{0,1,x,x+2\} &
 -x-2,\ -x,\ 2-x,\ -1,\ 2,\ x-2,\ x+4,\ 2x-1 .
\end{array}
\]
\datatitle{tab:forms}{The shared and disjoint cases and a selection of their off-diagonal outputs.}
At least two of the eight expressions in the applicable row must agree.
Equal slopes have distinct intercepts differing by at most nine.
Unequal slopes give a rational parameter \(x=n/d\) reduced modulo
\(p\), with \(1\le d\le3\). Solving each pair of expressions yields
twelve parameters for I and fourteen for II.

For each parameter multiply the template by \(d\) and compute its
integer reflection set. Repeated points or an intersection with
the reflection set over the integers persist in every residue field.
Table~\ref{tab:generic} gives the survivors. Reduction modulo \(p\) can identify distinct
integer reflections only if \(p\) divides their nonzero difference.
Table~\ref{tab:exceptions} records each such parameter--prime pair
with \(p\ge17\), including its modular count. The scaling factor
\(d\) is invertible in every relevant field. All counts are at least
eight. This contradicts \(|R(B)|\le7\).
\end{proof}

\begin{table}[h!]\small
\centering
\begin{tabular}{ccl}
Template & Candidates & Surviving parameter : integer count\\
\hline
I & 12 & \(-6:10,\ -5:10,\ -4:10,\ -2:10,\ 4:9,\ 7:10,\ 9:10\)\\
II & 14 & \(-5:9,\ -1/3:9,\ 1/3:10,\ 3/2:10,\ 4:9,\ 5:10\)\\
\end{tabular}
\datatitle{tab:generic}{Rational collision parameters after the repeated-point and
progression tests. The candidate column counts parameters before the tests.}
\end{table}

\begin{table}[htbp]\small
\centering
\begin{tabular}{cl@{\qquad}cl}
\multicolumn{2}{c}{Template I} & \multicolumn{2}{c}{Template II}\\
Parameter & Prime : modular count & Parameter & Prime : modular count\\
\hline
\(-6\) & \(17:8,\ 19:9,\ 23:9\) & \(-5\) & \(17:8\)\\
\(-5\) & \(17:8,\ 19:9\) & \(-1/3\) & \(17:8\)\\
\(-4\) & \(17:9,\ 19:9\) & \(1/3\) & \(17:9,\ 19:9\)\\
\(7\) & \(17:9,\ 19:9\) & \(3/2\) & \(17:9,\ 19:9\)\\
\(9\) & \(19:9\) & \(4\) & \(17:8\)\\
 & & \(5\) & \(17:8,\ 19:9\)\\
\end{tabular}
\datatitle{tab:exceptions}{All nineteen drops in reflection count at primes \(p\ge17\).}
\end{table}

\par\smallskip
\newpage
\noindent\begin{minipage}{\linewidth}
\noindent\begin{minipage}{.42\linewidth}
\centering\small\setlength{\unitlength}{1pt}
\begin{picture}(178,57)
\PLat{17}{48}{\(-15\)}\PLat{71}{48}{\(2\)}
\PLat{108}{48}{\(-12\)}\PLat{162}{48}{\(5\)}
\PLat{44}{9}{\PLpaint{sea}{\(\mathbf{2}\)}}
\PLat{135}{9}{\PLpaint{hot}{\(\mathbf{5}\)}}
\put(0,0){\PLpaint{sea}{\linethickness{1.5pt}\qbezier(17,39)(30.5,28.5)(44,18)}}
\put(0,0){\PLpaint{sea}{\linethickness{1.5pt}\qbezier(71,39)(57.5,28.5)(44,18)}}
\put(0,0){\PLpaint{hot}{\linethickness{1.5pt}\qbezier(108,39)(121.5,28.5)(135,18)}}
\put(0,0){\PLpaint{hot}{\linethickness{1.5pt}\qbezier(162,39)(148.5,28.5)(135,18)}}
\end{picture}
\end{minipage}\hfill
\begin{minipage}{.56\linewidth}\raggedright
In Table~\ref{tab:exceptions}, row I with \(x=-6\equiv11\bmod 17\)
gives the sharp quartet. The six unpaired integer outputs
\(-13,-3,-1,6,8,12\) give distinct residues
\(4,14,16,6,8,12\). Figure~\ref{fig:drop} accounts for the drop to eight.
\end{minipage}
\figtitle{fig:drop}{The two pairs of reflections that coalesce modulo \(17\).}
\end{minipage}
\section*{Concluding remarks}
The endpoint would confine twelve outputs to seven residues.
Even the two mergers in Figure~\ref{fig:drop} leave eight, which explains
why the quartet bound suffices.

Version 1.0.0 omitted Zhang and Li's preprint of 20 September 2026.
Priority for the sharp reflection bound remains undetermined.

\section*{Verification}

In the \href{https://github.com/troytsv/project-lemma/tree/four-point-restricted-sums-v1.0.5/problems/003-four-point-restricted-sums}{tagged source}, run
\texttt{python check\_reflections.py} in the problem directory.
It regenerates Tables~\ref{tab:forms}--\ref{tab:exceptions} by exact
rational arithmetic, checking 26 parameters and 19 exceptional cases.
A separate Lean~4.36.0 replay in \texttt{formal/VERIFICATION.log}
checks Theorems~\ref{thm:sum} and~\ref{thm:ref} and the sharpness example
against three independent contracts over \texttt{Finset (ZMod p)}.
Its certificate has 102 forks, 2,755 leaves and fuel five. The proofs
use only propositional extensionality, classical choice and quotient soundness.
\par\smallskip\noindent{\ttfamily\footnotesize
\def\tagaddress{https://github.com/troytsv/project-lemma/releases/tag/four-point-restricted-sums-v1.0.5}%
\href{\tagaddress}{\tagaddress}\par}

\paragraph{Contributions.} Troy Valiyaparampil selected the problem and set the verification requirements. AI systems in OpenAI Codex reviewed prior work, developed the reductions, performed the computations, formalized the proofs in Lean and drafted the paper.

\PLreferences
\bibliographystyle{plain}
\bibliography{references}
\end{document}